\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tikz,pgfplots,hyperref}
\pgfplotsset{compat=1.16}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\definecolor{figblue}{HTML}{2A78D6}
\definecolor{figorange}{HTML}{EB6834}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{problem}[theorem]{Problem}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\B}{\mathcal B}
\newcommand{\K}{\mathbf K}
\newcommand{\J}{\mathbf J}
\newcommand{\U}{\mathbf U}

\newcommand{\vp}{\vec p}
\newcommand{\vG}{\vec G}
\title{Knot Entropy and Exponential Localization in Lattice Tubes}
\author{Makoto Ozawa}
\date{December 24, 2026}
\begin{document}\maketitle
\begin{abstract}
Let $\T$ be a tube in the cubic lattice with rectangular cross-section. We cut polygons in $\T$ along the planes that meet them in exactly two points, and show that the generating function of unknotted polygons satisfies an exact matrix renewal equation. Suppose that the exponential growth rate of the indecomposable blocks of this decomposition, including the end blocks, is strictly smaller than that of unknotted polygons. Then the number of $n$-edge unknotted polygons in $\T$ is asymptotic to $A\mu^n$ with an exponentially small relative error. For a fixed nontrivial knot type $K$ that occurs in $\T$, the number of $n$-edge polygons is $\mu^n$ times a polynomial in $n$ whose degree is the number of prime factors of $K$, again up to an exponentially small relative error. The ratio of its leading coefficient to $A$ is a product over the prime factors. The total size of the knotted blocks has a uniform exponential tail and converges in distribution, and the prime factors appear in separate blocks, whose positions, measured by the fraction of edges to their left, converge jointly to the order statistics of independent uniform variables on $[0,1]$. We verify the hypothesis by computer-assisted certificates, which require no recognition of knots, for all rectangular cross-sections with at most $21$ lattice vertices. This proves the Knot Entropy Conjecture for polygons in these tubes. Previously the order of magnitude was known for the $2\times1$ tube.
\end{abstract}

\section{Introduction}
\subsection{Results}
For integers $a,b\ge1$ let $\T=\T_{a,b}=\Z\times\{0,\dots,a\}\times\{0,\dots,b\}$, regarded as a subgraph of the cubic lattice and called the $a\times b$ tube. Let $A=(a+1)(b+1)$ be the number of vertices of its cross-section. A polygon is a self-avoiding closed lattice path, and polygons in $\T$ are counted up to translation along the tube. Let $p_n(K)$ be the number of $n$-edge polygons of knot type $K$ in $\T$. Mirror images are not identified, and $U$ denotes the unknot. The length $n$ is always even, and so are all limits in $n$. The number of prime factors of $K$, with multiplicity, is $\nu(K)$. A knot type is \emph{realizable} in $\T$ if some polygon in $\T$ has that type.

Orlandini, Tesi, Janse van Rensburg and Whittington \cite{OTJW} conjectured for polygons in $\Z^3$ that the exponential growth rate does not depend on the knot type, and that each prime factor contributes a factor $n$ to the number of polygons. We prove a sharp form of this statement in tubes of small cross-section.

\begin{theorem}\label{main}
Let $\T$ be a tube whose rectangular cross-section has at most $21$ vertices. There are $\mu>1$, $A_U>0$ and $\gamma>0$ such that
\[p_n(U)=A_U\,\mu^n\bigl(1+O(e^{-\gamma n})\bigr).\]
If $K$ is a nontrivial knot type that is realizable in $\T$, then there is a real polynomial $P_K$ of degree $\nu(K)$ with leading coefficient $A_K>0$ such that
\[p_n(K)=\mu^n\bigl(P_K(n)+O(e^{-\gamma n})\bigr).\]
Moreover the total size of the knotted part of a random $n$-edge polygon of type $K$ in $\T$ has an exponential tail, uniformly in $n$, and converges in distribution as $n\to\infty$.
\end{theorem}
Up to exchanging the two sides of the cross-section, there are $16$ such tubes: $\T_{a,1}$ with $1\le a\le9$, $\T_{a,2}$ with $2\le a\le6$, $\T_{3,3}$ and $\T_{4,3}$. A knot type is realizable in $\T$ if and only if its trunk is less than the number $A$ of vertices of the cross-section (Theorem \ref{trunkthm}). So the theorem applies to $K$ in at least one of these tubes if and only if $\operatorname{trunk}(K)\le20$. Since the trunk is at most twice the bridge number, this includes all knots of bridge number at most $10$, in the $6\times2$ tube. In the $1\times1$ tube only unknots occur. The knotted part is defined in Section \ref{blocks}, and the precise statements are Theorems \ref{sharp}, \ref{local} and \ref{pearls}. The ratio $A_K/A_U$ is given by the product formula \eqref{product}. In particular
\[\frac{p_n(K)}{p_n(U)}\sim\frac{A_K}{A_U}\,n^{\nu(K)} .\]

\subsection{Method}
A plane $x=i+\frac12$ that meets a polygon in exactly two points is called a $2$-section. Cutting a polygon along all its $2$-sections gives \emph{blocks}, and the knot type of the polygon is the connected sum of the types of its blocks. Hence a polygon is unknotted if and only if all its blocks are, and blocks with matching ends can be concatenated freely. This gives an exact renewal equation for the generating function of unknots, with finitely many states. Let $b_{\T}$ be the exponential growth rate of the blocks of all knot types, and $h_U$ that of unknotted polygons. If
\begin{equation}\label{gap}
b_{\T}<h_U ,
\end{equation}
then the generating functions of the blocks are analytic beyond the radius of convergence of the generating function of unknots. The latter therefore has simple poles on its circle of convergence, and each knotted prime block raises the order of the pole by one.

Condition \eqref{gap} is verified by two nonnegative matrices. An upper bound for $b_{\T}$ is obtained from a transfer matrix that forgets how the strands are connected, and a lower bound for $h_U$ from polygons all of whose sections are $2$-sections, which are automatically unknotted. No knot recognition is needed.

\subsection{Relation to earlier work}
Beaton, Ishihara, Atapour, Eng, Vazquez, Shimokawa and Soteros \cite{Beaton} proved for the $2\times1$ tube that
\[C_1n^{\nu(L)}p_n(U)\le p_n(L)\le C_2n^{\nu(L)}p_n(U)\]
for all nontrivial non-split links $L$ occurring in the tube and all large $n$; see also \cite{Letter}. Their upper bound is based on a theorem that $4$-plats can be unknotted by inserting braids of bounded size. They remark that this argument does not easily extend to the $3\times1$ tube. Their lower bound is based on a pattern theorem for unknots, obtained by comparing the growth rate of polygons without $2$-sections with that of unknots. The comparison \eqref{gap} is of the same kind. The new point here is that this comparison, for blocks with open ends, also yields the upper bound and the sharp asymptotics, with no unknotting theorem. In \cite{Letter} the existence of the entropic exponent of the unknot in the $2\times1$ tube is stated as an open problem, with strong numerical evidence that it is zero. Theorem \ref{main} confirms this, and it also gives the existence of the limits of $p_n(K)/(n^{\nu(K)}p_n(U))$. Numerical evidence for the conjecture in larger tubes was given in \cite{BES}. The decomposition at $2$-sections and its use to define the size of the knotted part of a polygon are also from the earlier work \cite{Soft,BES,Beaton,Letter}.

For knots, Theorem \ref{main} thus contains the two-sided bounds of \cite{Beaton} for the $2\times1$ tube up to the values of the constants, and extends them to larger tubes. It does not cover links, and it has no counterpart to the results of \cite{Beaton} on unknotting $4$-plats and on unknotting embeddings by a bounded number of insertions of bounded size, which are of independent interest. The conjecture in $\Z^3$ remains open, and Section \ref{wide} explains why the present method is not expected to reach it without new input.

\section{Blocks}\label{blocks}
\subsection{Pieces and oriented types}
We use oriented polygons, because the connected sum of two unoriented noninvertible knots is not well defined. Oriented knot types are written in boldface, $-\K$ is the reverse of $\K$, and $\U$ is the unknot. By Schubert's theorem \cite{Schubert}, oriented knot types form a free commutative monoid under connected sum, generated by the oriented prime types. Let $\vp_n(\K)$ be the number of oriented $n$-edge polygons in $\T$ of oriented type $\K$, up to translation along the tube. If $K$ is the unoriented type of $\K$, then
\begin{equation}\label{orient}
p_n(K)=\vp_n(\K)\ \text{ if }\K\ne-\K,\qquad p_n(K)=\tfrac12\,\vp_n(\K)\ \text{ if }\K=-\K .
\end{equation}

Let $P$ be an oriented polygon in $\T$ with a $2$-section $x=i+\frac12$. It crosses the plane once from left to right, at a position $v_1$ of the cross-section, and once from right to left, at a position $v_2\ne v_1$. We call $(v_1,v_2)$ the \emph{state} of $P$ at the $2$-section. Let $\Omega$ be the set of the $A(A-1)$ ordered pairs of distinct positions.

Cutting $P$ along some of its $2$-sections gives \emph{pieces}, and cutting along all of them gives \emph{blocks}. The part of $P$ on either side of a $2$-section is an arc. So a piece between two $2$-sections, with states $(v_1,v_2)$ on the left and $(w_1,w_2)$ on the right, consists of an arc from $v_1$ to $w_1$ and an arc from $w_2$ to $v_2$. The first and the last piece are single arcs. The \emph{size} $|\beta|$ of a piece $\beta$ is the number of its edges, where the two edges crossing a $2$-section are counted in the piece to the left. The sizes of the pieces add up to $|P|$. Every piece has positive size. See Figure \ref{figblocks}.

We close a piece $\beta$ as follows. At each end that is a $2$-section, the two crossing edges are cut at the plane, and the two points obtained are joined by the straight segment in the plane. The result is an oriented simple closed curve, whose knot type we denote by $\K(\beta)$. A plane together with the point at infinity is a $2$-sphere that meets $P$ transversely in two points, and the segment is an arc in this sphere joining them. So cutting $P$ at a $2$-section and closing both sides by the segment is a decomposition of $P$ as an oriented connected sum. By induction $P$ is the connected sum of the $\K(\beta)$ over its pieces. A piece is \emph{knotted} if $\K(\beta)\ne\U$. Since $\K(P)=\U$ forces all $\K(\beta)=\U$, a polygon is unknotted if and only if all its blocks are unknotted, and a polygon of type $K$ has at most $\nu(K)$ knotted blocks.

Conversely, let $\beta_1,\dots,\beta_k$ be a first block, some middle blocks and a last block, such that the right state of each is the left state of the next. They can be translated along the tube and glued to an oriented polygon with exactly these blocks. Hence
\begin{itemize}
\item[($\ast$)] oriented polygons in $\T$ with at least one $2$-section correspond bijectively to sequences consisting of a first block, any number of middle blocks, and a last block, with matching states. The type is the connected sum of the types of the blocks, and the length is the sum of the sizes.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.82cm,y=.5cm,>=Stealth,line cap=round,line join=round]
\fill[figorange!22] (5.5,-.6) rectangle (8.5,5.6);
\draw[gray!60] (-.8,-.6)--(13.8,-.6) (-.8,5.6)--(13.8,5.6);
\foreach \x in {.5,1.5,4.5,5.5,8.5,9.5,10.5,12.5} \draw[dashed,gray] (\x,-.9)--(\x,5.9);
\begin{scope}[figblue,line width=1.3pt]
% lower strand
\draw (0,1)--(1,1)--(1,0)--(5,0)--(5,1)--(9,1)--(9,0)--(12,0)--(12,1)--(11,1)--(11,2)--(13,2);
% caps
\draw (0,1)--(0,3) (13,2)--(13,4);
% upper strand, left and right of the knot
\draw (0,3)--(4,3)--(4,4)--(2,4)--(2,5)--(5,5)--(5,3)--(6.8,3);
\draw (7.2,3)--(8,3)--(8,5)--(6,5)--(6,3.35) (6,2.65)--(6,2)--(7,2)--(7,4)--(7.8,4);
\draw (8.2,4)--(13,4);
\end{scope}
\draw[->,figblue,line width=1.3pt] (9.9,4)--(10.1,4);
\draw[->,figblue,line width=1.3pt] (10.1,0)--(9.9,0);
\fill (1.5,3) circle (2pt) node[above right,inner sep=2pt] {\small $v_1$};
\fill (1.5,0) circle (2pt) node[above right,inner sep=2pt] {\small $v_2$};
\node[below] at (0,-.9) {\small first};
\node[below] at (3,-.9) {\small unknotted};
\node[below] at (7,-.9) {\small knotted};
\node[below] at (11.5,-.9) {\small unknotted};
\node[below] at (13.1,-.9) {\small last};
\draw[->] (12.9,6.5)--(13.8,6.5) node[right]{\small $x$};
\end{tikzpicture}
\caption{A polygon in a tube, cut at its $2$-sections (dashed) into nine blocks; schematic, projected along one side of the cross-section. Inside the three wide blocks every section has at least four points. The shaded block has the type of a trefoil, and all other blocks are unknotted, so the polygon is a trefoil. At the second dashed plane the state is $(v_1,v_2)$.}
\label{figblocks}
\end{figure}

\subsection{Connectors}
\begin{lemma}\label{conn}
For $\omega,\omega'\in\Omega$, all pieces with left state $\omega$ and right state $\omega'$ have sizes of the same parity. There is a constant $C_{\T}$ such that for every $\ell\ge C_{\T}$ of this parity there is an unknotted piece of size $\ell$ from $\omega$ to $\omega'$ all of whose sections are $2$-sections.
\end{lemma}
\begin{proof}
Let $\omega=(v_1,v_2)$, $\omega'=(w_1,w_2)$, and let $c(v)\in\Z/2$ be the parity of the coordinate sum of $v$. In a piece with $g$ layers the two arcs have lengths congruent to $c(v_j)+c(w_j)+g-1$ inside the piece. With the two crossing edges, the size is congruent to
\begin{equation}\label{parity}
\sigma(\omega)+\sigma(\omega'),\qquad\sigma(v_1,v_2)=c(v_1)+c(v_2).
\end{equation}
The cross-section is a grid with both sides at least one, hence $2$-connected. By Menger's theorem any two $2$-sets of its vertices are joined by two vertex-disjoint paths, where a common vertex may serve as a path of length zero. Let $q_0,q_1,q_2,q_3$ be the vertices of a unit square in cyclic order. In one layer join $\{v_1,v_2\}$ to $\{q_0,q_2\}$, and in a later layer join $\{q_0,q_2\}$ to $\{w_1,w_2\}$. If this pairs $v_1$ with $w_2$, insert in between one layer with the edges $q_0q_1,q_2q_3$ and one with the edges $q_1q_2,q_3q_0$, which together exchange $q_0$ and $q_2$; see Figure \ref{figconn}. Each additional layer without edges increases the size by two. So all large sizes of the right parity occur. Both arcs are weakly monotone in $x$, and strictly monotone after a small perturbation. The closure then has one maximum and one minimum with respect to $x$, so it is unknotted.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.82cm,y=.82cm,line cap=round,line join=round]
\begin{scope}[shift={(0,0)}]
\draw[gray!45] (0,0)--(3,0) (0,1)--(3,1) (0,2)--(3,2) (0,0)--(0,2) (1,0)--(1,2) (2,0)--(2,2) (3,0)--(3,2);
\draw[figblue,line width=1.6pt,] (0,2)--(0,1)--(0,0)--(1,0);
\draw[figblue,fill=white,line width=1pt] (0,2) circle (2.6pt); \fill[figblue] (1,0) circle (2.8pt);
\draw[figorange,line width=1.6pt,densely dashed] (3,0)--(3,1)--(2,1);
\draw[figorange,fill=white,line width=1pt] (3,0) circle (2.6pt); \fill[figorange] (2,1) circle (2.8pt);
\node[below,inner sep=4pt] at (1,0) {\scriptsize $q_0$};\node[below,inner sep=4pt] at (2,0) {\scriptsize $q_1$};\node[above,inner sep=4pt] at (2.2,1) {\scriptsize $q_2$};\node[above,inner sep=4pt] at (.8,1) {\scriptsize $q_3$};
\node[above,inner sep=4pt] at (0,2) {\scriptsize $v_1$};\node[below,inner sep=4pt] at (3,0) {\scriptsize $v_2$};
\node[below] at (1.5,-.55) {\small from $\omega$ to $\{q_0,q_2\}$};
\end{scope}
\begin{scope}[shift={(4.4,0)}]
\draw[gray!45] (0,0)--(3,0) (0,1)--(3,1) (0,2)--(3,2) (0,0)--(0,2) (1,0)--(1,2) (2,0)--(2,2) (3,0)--(3,2);
\draw[figblue,line width=1.6pt,] (1,0)--(2,0);
\draw[figblue,fill=white,line width=1pt] (1,0) circle (2.6pt); \fill[figblue] (2,0) circle (2.8pt);
\draw[figorange,line width=1.6pt,densely dashed] (2,1)--(1,1);
\draw[figorange,fill=white,line width=1pt] (2,1) circle (2.6pt); \fill[figorange] (1,1) circle (2.8pt);
\node[below,inner sep=4pt] at (1,0) {\scriptsize $q_0$};\node[below,inner sep=4pt] at (2,0) {\scriptsize $q_1$};\node[above,inner sep=4pt] at (2.2,1) {\scriptsize $q_2$};\node[above,inner sep=4pt] at (.8,1) {\scriptsize $q_3$};
\node[below] at (1.5,-.55) {\small exchange, first layer};
\end{scope}
\begin{scope}[shift={(8.8,0)}]
\draw[gray!45] (0,0)--(3,0) (0,1)--(3,1) (0,2)--(3,2) (0,0)--(0,2) (1,0)--(1,2) (2,0)--(2,2) (3,0)--(3,2);
\draw[figblue,line width=1.6pt,] (2,0)--(2,1);
\draw[figblue,fill=white,line width=1pt] (2,0) circle (2.6pt); \fill[figblue] (2,1) circle (2.8pt);
\draw[figorange,line width=1.6pt,densely dashed] (1,1)--(1,0);
\draw[figorange,fill=white,line width=1pt] (1,1) circle (2.6pt); \fill[figorange] (1,0) circle (2.8pt);
\node[below,inner sep=4pt] at (1,0) {\scriptsize $q_0$};\node[below,inner sep=4pt] at (2,0) {\scriptsize $q_1$};\node[above,inner sep=4pt] at (2.2,1) {\scriptsize $q_2$};\node[above,inner sep=4pt] at (.8,1) {\scriptsize $q_3$};
\node[below] at (1.5,-.55) {\small exchange, second layer};
\end{scope}
\begin{scope}[shift={(13.2,0)}]
\draw[gray!45] (0,0)--(3,0) (0,1)--(3,1) (0,2)--(3,2) (0,0)--(0,2) (1,0)--(1,2) (2,0)--(2,2) (3,0)--(3,2);
\draw[figblue,line width=1.6pt,] (2,1)--(2,2)--(3,2);
\draw[figblue,fill=white,line width=1pt] (2,1) circle (2.6pt); \fill[figblue] (3,2) circle (2.8pt);
\draw[figorange,line width=1.6pt,densely dashed] (1,0)--(0,0)--(0,1);
\draw[figorange,fill=white,line width=1pt] (1,0) circle (2.6pt); \fill[figorange] (0,1) circle (2.8pt);
\node[below,inner sep=4pt] at (1,0) {\scriptsize $q_0$};\node[below,inner sep=4pt] at (2,0) {\scriptsize $q_1$};\node[above,inner sep=4pt] at (2.2,1) {};\node[above,inner sep=4pt] at (.8,1) {\scriptsize $q_3$};
\node[right,inner sep=4pt] at (2,1) {\scriptsize $q_2$};\node[above,inner sep=4pt] at (3,2) {\scriptsize $w_1$};\node[above,inner sep=4pt] at (0,1) {\scriptsize $w_2$};
\node[below] at (1.5,-.55) {\small from $\{q_0,q_2\}$ to $\omega'$};
\end{scope}
\end{tikzpicture}
\caption{The four layers of a connector in Lemma \ref{conn}, seen along the tube. Open circles are the points where the strands enter a layer from the left, and full circles are the points where they leave it to the right. The two middle layers are inserted only if the pairing has to be changed.}
\label{figconn}
\end{figure}

\subsection{Realizable knot types}
The trunk of a knot type $K$, introduced in \cite{Trunk}, is
\[\operatorname{trunk}(K)=\min_{\gamma}\max_{t\in\mathbb R}|h^{-1}(t)\cap\gamma|,\]
where $h$ is a linear height function on $\mathbb R^3$, $\gamma$ runs over the smooth curves of type $K$ on which $h$ is a Morse function with critical points at distinct heights, and $t$ runs over the regular values of $h|_\gamma$.
\begin{theorem}[Ishihara et al.\ \cite{Tubes}]\label{trunkthm}
A knot type $K$ is realizable in $\T_{a,b}$ if and only if $\operatorname{trunk}(K)<(a+1)(b+1)$.
\end{theorem}
It was asked in \cite{Trunk} whether $\operatorname{trunk}(K_1\#K_2)=\max\{\operatorname{trunk}(K_1),\operatorname{trunk}(K_2)\}$, and Davies and Zupan proved this \cite{DZ}. The two results together give the following.
\begin{corollary}\label{factors}
A nontrivial knot type is realizable in $\T$ if and only if all its prime factors are realizable in $\T$.
\end{corollary}

\subsection{Growth rates}
Let $\B_m$ be the set of oriented blocks of size $m$, of arbitrary knot type, up to translation along the tube. It includes first and last blocks and whole polygons without $2$-sections. For a knot type $K$ let $\B_m(K)$ be the set of knotted blocks of size $m$ that occur in polygons of type $K$ in $\T$. Put
\[b_{\T}=\limsup_{m\to\infty}\frac1m\log|\B_m|,\quad b(K)=\limsup_{m\to\infty}\frac1m\log|\B_m(K)|,\quad h_K=\limsup_{n\to\infty}\frac1n\log p_n(K),\]
where $m$ is not restricted to even integers and $\log0=-\infty$. Clearly $b(K)\le b_{\T}$.

\section{The renewal equation}
For $\omega,\omega'\in\Omega$ define power series with nonnegative coefficients
\[R_{\omega\omega'}(x)=\sum_\beta x^{|\beta|},\qquad s_\omega(x)=\sum_\beta x^{|\beta|},\qquad e_\omega(x)=\sum_\beta x^{|\beta|},\]
where $\beta$ runs over the unknotted middle blocks from $\omega$ to $\omega'$, over the unknotted first blocks with right state $\omega$, and over the unknotted last blocks with left state $\omega$, respectively. Let $W_{\U}(x)$ be the generating function of oriented unknots without $2$-sections. For a nontrivial oriented type $\J$ define $Q_{\J}(x)$, $s_{\J}(x)$, $e_{\J}(x)$ and $W_{\J}(x)$ in the same way from blocks of type $\J$. Put $\vG_{\K}(x)=\sum_n\vp_n(\K)x^n$ and $N(x)=\sum_{k\ge0}R(x)^k$, as formal power series.

\begin{proposition}\label{renewal}
As formal power series,
\begin{equation}\label{GU}
\vG_{\U}=W_{\U}+s^{T}N\,e .
\end{equation}
For nontrivial $\K$,
\begin{equation}\label{GK}
\vG_{\K}=W_{\K}+\sum_{f=1}^{\nu(K)}\ \sum_{\J_1\#\cdots\#\J_f=\K}\bigl(s^TN\,Q_{\J_1}N\cdots N\,Q_{\J_f}N\,e+\mathcal E_{\J_1,\dots,\J_f}\bigr),
\end{equation}
where the inner sum is over ordered $f$-tuples of nontrivial oriented types. Here $\mathcal E$ collects the terms in which the first block is knotted ($s^TN\,Q_{\J_1}$ is replaced by $s_{\J_1}^T$), the last block is knotted ($Q_{\J_f}N\,e$ is replaced by $e_{\J_f}$), or both (with $f\ge2$, and for $f=2$ the term $s_{\J_1}^TN\,e_{\J_2}$). The sum in \eqref{GK} is finite.
\end{proposition}
\begin{proof}
Equation \eqref{GU} is ($\ast$) together with the fact that a polygon is unknotted if and only if all its blocks are. For \eqref{GK}, list the types $\J_1,\dots,\J_f$ of the knotted blocks of a polygon from left to right. Between consecutive knotted blocks there is an arbitrary sequence of unknotted middle blocks. The finiteness follows from unique factorization.
\end{proof}

\begin{theorem}[Block entropy]\label{blockentropy}
For every tube $\T$ and every $K$ realizable in $\T$, $h_K=\max\{h_U,b(K)\}$.
\end{theorem}
\begin{proof}
Let $0<x<\min\{e^{-h_U},e^{-b(K)}\}$. Then $\vG_{\U}(x)<\infty$. The entries of $s(x)$ and $e(x)$ are positive, because any two positions are joined by a path in a layer, so $N(x)$ is finite by \eqref{GU}. The other factors in \eqref{GK} are finite since $x<e^{-b(K)}$. Hence $\vG_{\K}(x)<\infty$, and $h_K\le\max\{h_U,b(K)\}$.

To prove $h_K\ge h_U$, fix a polygon $Q$ of type $K$ in $\T$. Given an unknot $\eta$ in $\T$, delete an edge of $Q$ in its last layer and an edge of $\eta$ in its first layer, and join the endpoints by a piece as in Lemma \ref{conn}, of bounded size, chosen by a fixed rule. Edges in the extremal layers exist because a vertex there cannot have both its edges parallel to the tube. The result is a polygon of type $K$ of length $|\eta|+O(1)$, and boundedly many $\eta$ give the same result.

To prove $h_K\ge b(K)$, associate to a block in $\B_m(K)$ its kind (first, middle, last, or whole polygon), its states and its oriented type. There are finitely many possibilities. For each one choose a polygon of type $K$ in which such a block occurs. By ($\ast$), every block with the same data can be substituted there, which gives a polygon of type $K$ of length $m+O(1)$. The block is recovered from it by giving its position.
\end{proof}

\section{Sharp asymptotics}
From now on assume $b_{\T}<h_U$, and put
\[x_0=e^{-h_U}<x_1=e^{-b_{\T}},\qquad\mu=1/x_0 .\]
All entries of $R,s,e,Q_{\J},s_{\J},e_{\J}$ and the series $W_{\U},W_{\K}$ converge in the disk $|x|<x_1$.

\begin{lemma}\label{pole}
The matrix $R(x_0)$ has spectral radius one. There are positive vectors $l,r$, unique up to scaling, with $l^TR(x_0)=l^T$ and $R(x_0)r=r$; normalize $l^Tr=1$. Let $m_0=x_0\,l^TR'(x_0)\,r>0$. There is $x_2\in(x_0,x_1)$ such that $N(x)=(I-R(x))^{-1}$ is meromorphic in a neighborhood of $|x|\le x_2$, with $\pm x_0$ as its only poles. These poles are simple, and near $x_0$
\[N(x)=\frac{1}{m_0}\,\frac{r\,l^T}{1-x/x_0}+(\text{analytic}).\]
\end{lemma}
\begin{proof}
By Lemma \ref{conn}, for all $\omega,\omega'$ some power of $R(x)$ has a positive $(\omega,\omega')$ entry when $x>0$, so $R(x)$ is irreducible. Its spectral radius $\rho(x)$ is continuous and strictly increasing on $(0,x_1)$. By \eqref{GU} and the positivity of $s$ and $e$, the series $\vG_{\U}(x)$ converges for $0<x<x_1$ exactly when $\rho(x)<1$. Since its radius of convergence is $x_0<x_1$, we get $\rho(x_0)=1$. The vectors $l,r$ are given by the Perron--Frobenius theorem. The eigenvalue $1$ of $R(x_0)$ is simple, so near $x_0$ there is an analytic eigenvalue $\lambda(x)$ with $\lambda(x_0)=1$ and $\lambda'(x_0)=l^TR'(x_0)r$, which is positive because $R'(x_0)$ is nonnegative and nonzero. This gives the simple pole and its residue.

Suppose that $|x|=x_0$ and $R(x)u=u$ with $u\ne0$. Then $|u|\le R(x_0)|u|$ entrywise, and multiplying by $l^T$ shows that equality holds. So $|u|$ is a positive multiple of $r$, and there is equality in the triangle inequality. Write $u_\omega=|u_\omega|\phi_\omega$. Whenever there is an unknotted block of size $m$ from $\omega$ to $\omega'$, we get $(x/x_0)^m\phi_{\omega'}=\phi_\omega$. Going along a sequence of such blocks from $\omega$ to itself of total size $\ell$ gives $(x/x_0)^\ell=1$. By Lemma \ref{conn} this holds for all large even $\ell$, so $x=\pm x_0$.

By \eqref{parity}, $R(-x)=\Delta R(x)\Delta$ with $\Delta=\operatorname{diag}((-1)^{\sigma(\omega)})$. So the behaviour at $-x_0$ is the same as at $x_0$. The determinant of $I-R(x)$ is analytic in $|x|<x_1$ and has no zeros in $|x|<x_0$. Its zeros on $|x|=x_0$ are $\pm x_0$, so there are no others in $|x|\le x_2$ for some $x_2>x_0$. See Figure \ref{figpoles}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.92,>=Stealth]
\fill[figblue!10] (0,0) circle (2.5);
\draw[figblue,dashed] (0,0) circle (2.5);
\draw[gray] (0,0) circle (1.95);
\draw[thick] (0,0) circle (1.4);
\draw[->,gray] (-3.1,0)--(3.3,0); \draw[->,gray] (0,-2.8)--(0,2.9);
\foreach \p in {-1.4,1.4} \draw[figorange,line width=1.8pt] (\p-.11,-.11)--(\p+.11,.11) (\p-.11,.11)--(\p+.11,-.11);
\node[below right,inner sep=3pt] at (1.38,-.06) {\small $x_0$};
\node[below left,inner sep=3pt] at (-1.36,-.06) {\small $-x_0$};
\draw (50:1.4)--(3.6,1.9) node[right] {\small $|x|=x_0=e^{-h_U}$: the poles $\pm x_0$};
\draw (25:1.95)--(3.6,1.15) node[right] {\small $|x|=x_2$: error term $O(x_2^{-n})$};
\draw (-25:2.5)--(3.6,-1.3) node[right] {\small $|x|=x_1=e^{-b_{\T}}$: the block series};
\node[right] at (3.6,-1.75) {\small \phantom{$|x|=x_1=e^{-b_{\T}}$: }converge inside};
\end{tikzpicture}
\caption{The entropy gap $b_{\T}<h_U$ in the complex plane (schematic). Both poles are simple for unknots, and they have order $\nu(K)+1$ for a knot type $K$ as in Theorem \ref{sharp}(c).}
\label{figpoles}
\end{figure}

For an oriented prime type $\J$ put
\[\rho_{\J}=\frac{1}{m_0}\,l^TQ_{\J}(x_0)\,r .\]
Reversing the orientation of a middle block from $(v_1,v_2)$ to $(w_1,w_2)$ of type $\J$ gives a middle block from $(v_2,v_1)$ to $(w_2,w_1)$ of type $-\J$. So $R$, $l$ and $r$ are invariant under the exchange of the two entries of all states, and $\rho_{\J}=\rho_{-\J}$.

\begin{lemma}\label{primeblock}
If $\J$ is prime and its unoriented type is realizable in $\T$, then $\rho_{\J}>0$.
\end{lemma}
\begin{proof}
Let $P$ be an oriented polygon of type $\J$ in $\T$. It occupies at least two layers, since a polygon in one layer is planar. Delete an edge in its first layer and an edge in its last layer. This leaves an arc leading from the first layer to the last layer and an arc leading back. Extend the two arcs by the two edges parallel to the tube at each end, and close them on each side by a path in the next layer. Such paths exist because the cross-section is connected, and one-layer first and last blocks are unknotted. The type is preserved: the planes between the old and the new layers are $2$-sections of the new polygon, the two one-layer blocks are unknotted, and the closure of the part between them is isotopic to $P$, because on each side the closing segment can be moved back along the two added half-edges to the deleted edge. So the new polygon has type $\J$. As $\J$ is prime, exactly one of its blocks is knotted, and it has type $\J$. Since the first and the last block are unknotted, it is a middle block. So $Q_{\J}\ne0$. The vectors $l$ and $r$ are positive, and the claim follows.
\end{proof}

\begin{theorem}[Sharp asymptotics]\label{sharp}
Let $\T$ be a rectangular tube with $b_{\T}<h_U$. There is $\gamma>0$, depending only on $\T$, with the following properties.
\begin{enumerate}
\item[(a)] There is $A_U>0$ with $p_n(U)=\mu^n(A_U+O(e^{-\gamma n}))$.
\item[(b)] For every knot type $K$ there is a real polynomial $P_K$ of degree at most $\nu(K)$, such that, for even $n$,
\[p_n(K)=\mu^n\bigl(P_K(n)+O(e^{-\gamma n})\bigr),\]
where the implied constant may depend on $K$. If $K$ is not realizable in $\T$, then $p_n(K)=0$ for all $n$ and $P_K=0$.
\item[(c)] Let $K$ be nontrivial and realizable in $\T$. Choose an orientation $\K$ and write $\K=k_1\J_1\#\cdots\#k_j\J_j$ with distinct oriented prime types $\J_i$ and $k_i\ge1$. Then $P_K$ has degree exactly $\nu(K)$, and its leading coefficient $A_K$ satisfies
\begin{equation}\label{product}
\frac{A_K}{A_U}=\iota_K\prod_{i=1}^{j}\frac{\rho_{\J_i}^{\,k_i}}{k_i!}>0,
\end{equation}
where $\iota_K=1$ if $K$ is invertible and $\iota_K=2$ otherwise.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) By \eqref{GU} and Lemma \ref{pole}, $\vG_{\U}$ is meromorphic near $|x|\le x_2$ with only the simple poles $\pm x_0$. Near $x_0$ it equals $c_0(1-x/x_0)^{-1}$ plus an analytic function, where
\[c_0=\frac{(s(x_0)^Tr)(l^Te(x_0))}{m_0}>0 .\]
It is an even function, because all polygons have even length. So the two poles contribute equally, and $\vp_n(\U)=2c_0\mu^n+O(x_2^{-n})$ for even $n$. Thus $A_U=c_0$ by \eqref{orient}, with $e^{-\gamma}=x_0/x_2$.

(b) Consider \eqref{GK}. All factors other than $N$ are analytic in $|x|<x_1$. A term with $f$ knotted blocks contains at most $f+1$ factors $N$, and at most $f$ if the first or the last block is knotted. So $\vG_{\K}$ is meromorphic near $|x|\le x_2$, its only possible poles are $\pm x_0$, and their order is at most $\nu(K)+1$. Since $\vG_{\K}$ is even, its principal parts add up to
\[\sum_{i=1}^{\nu(K)+1}a_i\left[\frac1{(1-x/x_0)^i}+\frac1{(1+x/x_0)^i}\right]\]
with real $a_i$, and the difference is analytic near $|x|\le x_2$. Hence for even $n$
\[\vp_n(\K)=2\mu^n\sum_{i=1}^{\nu(K)+1}a_i\binom{n+i-1}{i-1}+O(x_2^{-n}).\]
The sum is a polynomial in $n$ of degree at most $\nu(K)$, and (b) follows from \eqref{orient}.

(c) Put $\nu=\nu(K)$. Poles of order $\nu+1$ arise only from terms with $\nu$ knotted blocks that are all middle blocks, hence of prime type. By Lemma \ref{pole} such a term contributes
\[\frac{s^Tr}{m_0}\Bigl(\prod_{i=1}^{\nu}\frac{l^TQ_{\J_i}r}{m_0}\Bigr)\frac{l^Te}{(1-x/x_0)^{\nu+1}}=\frac{c_0\prod_i\rho_{\J_i}}{(1-x/x_0)^{\nu+1}}\]
to the leading part at $x_0$, with all functions evaluated at $x_0$. This does not depend on the order of the factors, and the number of orderings of the prime factors of $\K$ is $\nu!/\prod k_i!$. Hence
\[a_{\nu+1}=c_0\,\frac{\nu!}{\prod_ik_i!}\prod_i\rho_{\J_i}^{k_i}.\]
Since $\binom{n+\nu}{\nu}$ has leading coefficient $1/\nu!$, the coefficient of $n^\nu$ in $\mu^{-n}\vp_n(\K)$ is $2c_0\prod_i\rho_{\J_i}^{k_i}/k_i!$ up to the exponentially small error. By Corollary \ref{factors} all prime factors of $K$ are realizable in $\T$, so the $\rho_{\J_i}$ are positive by Lemma \ref{primeblock}. The claim follows from \eqref{orient}.
\end{proof}

For a prime knot $K$ realizable in $\T$, for example, $p_n(K)=\mu^n(A_Kn+B_K+O(e^{-\gamma n}))$.

\begin{corollary}
In the situation of Theorem \ref{sharp}(c), $\lim_n p_n(K)/(n^{\nu(K)}p_n(U))=A_K/A_U$. If $K_1,K_2$ are invertible and realizable in $\T$, and have no common prime factor, then
\[\lim_{n\to\infty}\frac{p_n(K_1\#K_2)\,p_n(U)}{p_n(K_1)\,p_n(K_2)}=1 .\]
\end{corollary}
\begin{proof}
By Corollary \ref{factors}, $K_1\#K_2$ is realizable in $\T$. The factorizations of $K_1$ and $K_2$ are invariant under reversal, so $\K_1\#\K_2$ is invertible. If $\J$ occurs in $\K_1$, then so does $-\J$, so neither occurs in $\K_2$. Apply \eqref{product}.
\end{proof}

The hypothesis also implies that most polygons have many $2$-sections. For unknots in the $2\times1$ tube this is the pattern theorem of \cite{Beaton}.
\begin{proposition}\label{many}
Let $b_{\T}<h_U$, and let $K$ be realizable in $\T$. There are $\epsilon,\alpha>0$ such that for all large even $n$ the proportion of $n$-edge polygons of type $K$ in $\T$ with fewer than $\epsilon n$ $2$-sections is at most $e^{-\alpha n}$.
\end{proposition}
\begin{proof}
Choose $b'$ with $\max\{b_{\T},0\}<b'<h_U$ and $C_0\ge1$ with $|\B_m|\le C_0e^{b'm}$ for all $m$. A polygon is determined by the sequence of its blocks, whose sizes are positive and add up to $n$. So the number of polygons with at most $\epsilon n+1$ blocks, of any knot type, is at most $\sum_{j\le\epsilon n+1}\binom{n-1}{j-1}C_0^je^{b'n}$. For small $\epsilon$ the growth rate of this bound is less than $h_U$, whereas $p_n(K)\ge c\mu^n$ for some $c>0$ and all large even $n$ by Theorem \ref{sharp}.
\end{proof}

\subsection*{A worked example}
The following example carries out the steps above for a finite family of blocks read off from Figure \ref{figblocks}. It is a model computation, not the count for an actual tube. We use only the projection in the figure: a state is written as the pair of heights at which the strands cross a $2$-section, the strand running to the right first, the third coordinates at equal states are assumed to agree, and sizes count the edges visible in the projection. The renewal argument of Proposition \ref{renewal} applies to any family of blocks that may be concatenated whenever their states match. The example is continued in Examples \ref{exloc} and \ref{excert}.

\begin{example}\label{worked}
\emph{Step 0: the blocks.} Write the states that occur in Figure \ref{figblocks} as
\[a=(3,1),\quad b=(3,0),\quad c=(5,0),\quad d=(4,1),\quad f=(4,0),\quad g=(4,2).\]
From left to right, the nine blocks of the figure are as follows.
\begin{center}\small
\begin{tabular}{lccccccccc}\toprule
states&$\to a$&$a\to b$&$b\to c$&$c\to a$&$a\to d$&$d\to f$&$f\to f$&$f\to g$&$g\to$\\
size&$4$&$3$&$12$&$5$&$17$&$3$&$2$&$8$&$2$\\
type&$U$&$U$&$U$&$U$&trefoil&$U$&$U$&$U$&$U$\\\bottomrule
\end{tabular}
\end{center}
We add two unknotted blocks with one layer, $a\to f$ and $f\to a$, each with two edges in the layer and hence of size $4$. They provide the connections that Lemma \ref{conn} provides in an actual tube. Each of the eleven blocks may be used any number of times. So the polygons built from them correspond to the walks from the first block to the last block in Figure \ref{figstates}, and the unknots to the walks that avoid the dashed arrow. We count each polygon with one orientation only. With both orientations all generating functions are multiplied by $2$; in particular $\vG_{\U}=2G_U$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,st/.style={circle,draw,minimum size=6.5mm,inner sep=0pt},every edge/.style={draw,->,figblue,line width=.9pt},lab/.style={font=\small,text=black}]
\node[st] (a) at (0,0) {$a$};\node[st] (b) at (-1.5,1.7) {$b$};\node[st] (c) at (1.5,1.7) {$c$};
\node[st] (f) at (4.6,0) {$f$};\node[st] (d) at (2.3,-1.8) {$d$};\node[st] (g) at (7.4,0) {$g$};
\path (a) edge node[lab,left=2pt] {$x^3$} (b) (b) edge node[lab,above] {$x^{12}$} (c) (c) edge node[lab,right=3pt] {$x^5$} (a)
(a) edge[bend left=12] node[lab,above] {$x^4$} (f) (f) edge[bend left=12] node[lab,below] {$x^4$} (a)
(f) edge[loop above,looseness=7] node[lab,above] {$x^2$} (f) (f) edge node[lab,above] {$x^8$} (g) (d) edge node[lab,below right] {$x^3$} (f);
\draw[->,figorange,line width=1.6pt,densely dashed] (a) to node[lab,below left] {$x^{17}$ (trefoil)} (d);
\draw[->,line width=.9pt] (-2.1,0) node[left] {\small first} -- node[lab,above] {$x^4$} (a);
\draw[->,line width=.9pt] (g) -- node[lab,above] {$x^2$} (9.3,0) node[right] {\small last};
\end{tikzpicture}
\caption{The blocks of Example \ref{worked} as arrows between the states. The exponent of $x$ is the size. The dashed arrow is the only knotted block.}
\label{figstates}
\end{figure}

\emph{Step 1: the renewal equation.} In the order $a,b,c,d,f,g$ the unknotted middle blocks give
\[R=\begin{pmatrix}
0&x^3&0&0&x^4&0\\
0&0&x^{12}&0&0&0\\
x^5&0&0&0&0&0\\
0&0&0&0&x^3&0\\
x^4&0&0&0&x^2&x^8\\
0&0&0&0&0&0\end{pmatrix},\]
and $s^T=(x^4,0,0,0,0,0)$, $e^T=(0,0,0,0,0,x^2)$. There are no polygons without $2$-sections in this family, so the term $W_{\U}$ in \eqref{GU} is $0$. The only nonzero entry of $Q$ is $Q_{ad}=x^{17}$. The polygon in the figure contributes the monomial $x^4\cdot x^{3+12+5}\cdot x^{17}\cdot x^{3+2+8}\cdot x^2=x^{56}$, which is one term in the expansion of $s^TR^3QR^3e$. Let
\[\Delta=\det(I-R)=(1-x^{20})(1-x^2)-x^8 .\]
Equation \eqref{GU} can be solved by hand. Let $F=Ne$, so that $F_\omega$ is the generating function of the walks from $\omega$ to the last block that avoid the dashed arrow. Then $F=RF+e$, that is,
\begin{align*}
F_a&=x^3F_b+x^4F_f,& F_b&=x^{12}F_c,& F_c&=x^5F_a,\\
F_f&=x^4F_a+x^2F_f+x^8F_g,& F_d&=x^3F_f,& F_g&=x^2 .
\end{align*}
Eliminating $F_b,F_c,F_g$ gives $(1-x^{20})F_a=x^4F_f$ and $(1-x^2)F_f=x^4F_a+x^{10}$. Hence
\[F_a=\frac{x^{14}}{\Delta},\qquad F_f=\frac{x^{10}(1-x^{20})}{\Delta},\qquad F_d=\frac{x^{13}(1-x^{20})}{\Delta},\]
and the generating function of the unknots built from these blocks is
\[G_U=s^TNe=x^4F_a=\frac{x^{18}}{\Delta}=x^{18}+x^{20}+x^{22}+x^{24}+2x^{26}+3x^{28}+\cdots .\]
The first term is the walk through $a,f,g$, of size $4+4+8+2$. A trefoil is a walk that uses the dashed arrow exactly once. Before it, the walk may return to $a$ any number of times, through $b,c$ or through $f$, so
\[N_{aa}=\Bigl(1-x^{20}-\frac{x^8}{1-x^2}\Bigr)^{-1}=\frac{1-x^2}{\Delta}.\]
Therefore the generating function of the trefoils is
\[G_K=s^TNQNe=x^4N_{aa}\cdot x^{17}\cdot F_d=\frac{x^{34}(1-x^{20})(1-x^2)}{\Delta^2}.\]

\emph{Step 2: the poles.} The family of blocks is finite, so its growth rate is $-\infty$ and the entropy gap condition holds trivially. The states $d$ and $g$ are not recurrent, but the restriction of $R$ to $\{a,b,c,f\}$ is irreducible, and the proof of Lemma \ref{pole} applies to it. For $0<x<1$ the equation $\Delta(x)=0$ is equivalent to
\[x^{20}+\frac{x^8}{1-x^2}=1 ,\]
where the left side is the generating function of the walks from $a$ to their first return to $a$. It is increasing, so there is exactly one solution $x_0$ in $(0,1)$. The zeros of $\Delta$ of smallest modulus are $\pm x_0$, and they are simple, with
\[x_0=0.848704\ldots,\qquad\mu=1/x_0=1.178266\ldots,\qquad h_U=\log\mu=0.164044\ldots .\]
The next zeros have modulus $0.958598\ldots$, so every $\gamma<0.1217$ is admissible. Put $u=x_0^4/(1-x_0^2)$. Up to scaling, the eigenvectors of $R(x_0)$ for the eigenvalue $1$ are
\[l^T=(1,\,x_0^3,\,x_0^{15},\,0,\,u,\,x_0^8u),\qquad r^T=(1,\,x_0^{17},\,x_0^5,\,x_0^3u,\,u,\,0),\]
as one checks using $x_0^{20}+x_0^4u=1$, which is the equation above. With the normalization $l^Tr=1$ this gives $m_0=2.968982\ldots$, the mean size of a block in a long polygon. The pole of $G_U$ is simple. For even $n$, the number of unknots built from these blocks is
\[q_n(U)=\mu^n\bigl(A_U+O(e^{-\gamma n})\bigr),\qquad A_U=\frac{2(s^Tr)(l^Te)}{m_0}=\frac{2x_0^{18}}{-x_0\Delta'(x_0)}=0.0278348\ldots .\]
The factor $2$ comes from the two poles $\pm x_0$.

\emph{Step 3: the prime factor.} The term $s^TNQNe$ contains two factors $N$, so the pole of $G_K$ has order $2=\nu(K)+1$. Hence
\[q_n(K)=\mu^n\bigl(A_Kn+B_K+O(e^{-\gamma n})\bigr),\qquad B_K=-0.0032126\ldots,\]
\[\frac{A_K}{A_U}=\rho=\frac{l^TQ(x_0)r}{m_0}=\frac{x_0^{16}(1-x_0^{20})(1-x_0^2)}{-x_0\Delta'(x_0)}=0.0052011\ldots .\]
The growth rate is that of the unknots, and the additional factor $n$ reflects the choice of the place of the knotted block. The exact coefficients compare with these formulas, without the error terms, as follows.
\begin{center}\small
\begin{tabular}{rrrrr}\toprule
$n$&$q_n(U)$&$A_U\mu^n$&$q_n(K)$&$(A_Kn+B_K)\mu^n$\\\midrule
$56$&$272$&$271.8$&$48$&$47.8$\\
$100$&$370\,627$&$370\,631.7$&$149\,990$&$149\,992.3$\\
$150$&$1\,352\,445\,277$&$1\,352\,445\,345.1$&$899\,037\,794$&$899\,037\,592.8$\\\bottomrule
\end{tabular}
\end{center}
The polygon of Figure \ref{figblocks} is one of the $48$ trefoils with $n=56$.

\emph{Step 4: the entropy gap.} Here the gap condition was trivial. In an actual tube there are infinitely many blocks, and the condition has to be verified. Example \ref{excert} shows how the two matrices of Section \ref{cert} do this, first for the present family and then for the $1\times1$ tube.

\emph{Why the connections are needed.} Without the two additional blocks, $\Delta$ is replaced by $(1-x^{20})(1-x^2)$, and
\[G_U=0,\qquad G_K=\frac{x^{34}}{(1-x^{20})(1-x^2)} .\]
For even $n\ge34$ the coefficient of $x^n$ in $G_K$ is $\lfloor(n-34)/20\rfloor+1$. It still grows linearly, because $x=1$ is a double pole. But $R$ is no longer irreducible on the recurrent states, the eigenvalue $1$ of $R(1)$ is not simple, and there are further poles at the other twentieth roots of unity. So the conclusions of Lemma \ref{pole} fail.
\end{example}

\section{Localization}
For a polygon $P$ in $\T$ let $M(P)$ be the total size of its knotted blocks. This depends only on the unoriented polygon. For prime $\J$ with $\rho_{\J}>0$ let $Y_{\J}$ be a random variable with
\[\mathbb E\,t^{Y_{\J}}=\frac{l^TQ_{\J}(tx_0)\,r}{l^TQ_{\J}(x_0)\,r}\qquad(0\le t<x_1/x_0).\]
It has an exponential tail.

\begin{theorem}[Exponential localization]\label{local}
Let $b_{\T}<h_U$, let $K$ be nontrivial and realizable in $\T$, and let $P_n$ be uniformly distributed on the $n$-edge polygons of type $K$ in $\T$.
\begin{enumerate}
\item[(a)] There are $C,\alpha>0$ with $\Pr(M(P_n)\ge m)\le Ce^{-\alpha m}$ for all large even $n$ and all $m\ge0$.
\item[(b)] As $n\to\infty$, $M(P_n)$ converges in distribution, with all moments, to the sum of independent variables $Y_{\J}$, one for each prime factor $\J$ of an orientation of $K$, with multiplicity.
\item[(c)] There is $C$ such that the expected number of edges that must be changed to turn $P_n$ into an unknot in $\T$ is at most $C$ for all large even $n$.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $1\le t<x_1/x_0$. The generating function $\sum_P t^{M(P)}x^{|P|}$, over oriented polygons of type $\K$, is obtained from \eqref{GK} by replacing $x$ by $tx$ in $Q_{\J},s_{\J},e_{\J},W_{\K}$ and leaving $N,s,e$ unchanged. These functions are analytic for $|x|<x_1/t$, and $x_1/t>x_0$. The proof of Theorem \ref{sharp} applies and gives
\[\lim_{n\to\infty}\mathbb E\,t^{M(P_n)}=\prod_{\J}\frac{l^TQ_{\J}(tx_0)r}{l^TQ_{\J}(x_0)r},\]
with the product over the prime factors with multiplicity. The same holds for $0<t<1$. So $\mathbb E\,t^{M(P_n)}$ is bounded for some $t>1$, which proves (a) by Markov's inequality, and (b) follows by the continuity theorem for generating functions and uniform integrability.

(c) Suppose that $P$ has a $2$-section. Replace each knotted middle block with $g$ layers, from $(v_1,v_2)$ to $(w_1,w_2)$, by two disjoint paths in its first layer joining $\{v_1,v_2\}$ to $\{w_1,w_2\}$, followed by two straight segments. Replace a knotted first or last block by a path in the layer adjacent to its $2$-section. The result is an unknot in $\T$, since it is a single polygon with unknotted blocks, regardless of how the ends are paired. Each replacement changes at most $2gA$ edges, and $g\le|\beta|+1$. If $P$ has no $2$-section, then $M(P)=|P|$, and $P$ can be replaced by a unit square, which changes at most $|P|+4$ edges. So at most $4AM(P)+4$ edges are changed.
\end{proof}
\begin{theorem}[Separation of the prime factors]\label{pearls}
Let $b_{\T}<h_U$, let $K$ be nontrivial and realizable in $\T$, put $\nu=\nu(K)$, and let $P_n$ be uniformly distributed on the $n$-edge polygons of type $K$ in $\T$.
\begin{enumerate}
\item[(a)] With probability $1-O(1/n)$, $P_n$ has exactly $\nu$ knotted blocks, each of them is a middle block, and each is of prime type.
\item[(b)] Conditionally on this event, the order in which the prime factors appear from left to right is asymptotically uniform among the distinct orderings of the prime factors of $K$.
\item[(c)] On this event let $nT_k$ be the total size, that is, the number of edges, of the blocks to the left of the $k$-th knotted block. Then $(T_1,\dots,T_\nu)$ converges in distribution to the increasingly ordered sequence of $\nu$ independent uniform variables on $[0,1]$. The limit is the same conditionally on any given order of the prime factors.
\end{enumerate}
\end{theorem}
\begin{proof}
The polygons that violate the condition in (a) are counted by terms of \eqref{GK} whose poles have order at most $\nu$. Their number is $O(n^{\nu-1}\mu^n)$, while $p_n(K)$ is of order $n^\nu\mu^n$. This proves (a). By the proof of Theorem \ref{sharp}, the numbers of oriented polygons of type $\K$ with the property in (a) are asymptotically equal for all distinct orderings of the oriented prime factors. If orientations are forgotten, each ordering of the unoriented factors arises from the same number of orderings of the oriented ones. This proves (b).

(c) Fix the order of the oriented factors. By Lemma \ref{pole} the coefficients of $N$ satisfy
\[[x^\ell]N_{\omega\omega'}=\frac{r_\omega l_{\omega'}}{m_0}\,\mu^\ell\bigl(1+(-1)^{\ell+\sigma(\omega)+\sigma(\omega')}\bigr)+O(x_2^{-\ell}).\]
For $\ell$ of the parity of $\sigma(\omega)+\sigma(\omega')$ this equals $2r_\omega l_{\omega'}m_0^{-1}\mu^\ell(1+O(e^{-\gamma\ell}))$, and for the other parity the coefficient is zero.
Fix also the first block, the last block and the knotted blocks $\beta_1,\dots,\beta_\nu$, with their states, and let $\ell_0,\dots,\ell_\nu$ be the total sizes of the $\nu+1$ sequences of unknotted middle blocks between them. Then $\sum\ell_i=n-q$, where $q$ is the total size of the fixed blocks, and the parity of each $\ell_i$ is prescribed. For $\ell_i$ of these parities, the number of polygons with given $\ell_0,\dots,\ell_\nu$ is a constant times $\mu^{n-q}\prod_i(1+O(e^{-\gamma\ell_i}))$. The number of tuples with some $\ell_i\le\log^2n$ is $O(n^{\nu-1}\log^2n)$. So $(\ell_0,\dots,\ell_\nu)/n$ converges to the uniform distribution on the simplex $\{t_i\ge0,\sum t_i=1\}$. The contribution of fixed blocks of total size $q$ to $\mu^{-n}n^{-\nu}$ times the number of polygons is bounded by a constant times the number of choices times $x_0^{q}$, and this is summable because $x_0<x_1$. By dominated convergence the same limit holds for $P_n$. The partial sums of a uniform point of the simplex are distributed as ordered independent uniform variables.
\end{proof}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth]
\begin{scope}
\draw[figblue,line width=1.3pt] (0,-.22) rectangle (6,.22);
\foreach \x/\j in {1.1/1,3.4/2,4.7/3} {\filldraw[fill=figorange!30,draw=figorange,line width=1pt] (\x,0) ellipse (.27 and .42); \node at (\x,0) {\scriptsize $\J_{\j}$}; \draw[densely dotted] (\x-.27,-.1)--(\x-.27,-1.1);}
\draw[->] (0,-1.1)--(6.4,-1.1);
\foreach \x/\l in {0/0,.83/nT_1,3.13/nT_2,4.43/nT_3,6/n} {\draw (\x,-1.17)--(\x,-1.03); \node[below] at (\x,-1.17) {\small $\l$};}
\draw[decorate,decoration={brace,amplitude=4pt}] (3.13,.55)--(3.67,.55) node[midway,above=4pt] {\small size $O(1)$};
\node at (3.2,-2) {\small number of edges to the left};
\end{scope}
\begin{scope}[shift={(8.1,-1.75)}]
\begin{axis}[width=7.2cm,height=4.9cm,xmin=0,xmax=1,ymin=0,ymax=3.3,axis lines=left,axis line style={gray},tick style={gray},
 xtick={0,.25,.5,.75,1},xticklabels={$0$,$\frac14$,$\frac12$,$\frac34$,$1$},ytick={0,1,2,3},ymajorgrids,grid style={gray!22},
 xlabel={position},ylabel={limit density},label style={font=\small},tick label style={font=\small},clip=false]
\addplot[figblue,line width=1.2pt,domain=0:1,samples=60]{3*(1-x)^2};
\addplot[figblue,line width=1.2pt,domain=0:1,samples=60]{6*x*(1-x)};
\addplot[figblue,line width=1.2pt,domain=0:1,samples=60]{3*x^2};
\node[right,font=\small] at (axis cs:.1,2.6) {$T_1$};
\node[above,font=\small] at (axis cs:.5,1.5) {$T_2$};
\node[left,font=\small] at (axis cs:.9,2.6) {$T_3$};
\end{axis}
\end{scope}
\end{tikzpicture}
\caption{Theorem \ref{pearls} for $\nu(K)=3$. Left: the prime factors appear as separate blocks of bounded size (schematic). Right: the limit densities $3(1-t)^2$, $6t(1-t)$ and $3t^2$ of the positions $T_1,T_2,T_3$, whose means are $\frac14,\frac12,\frac34$.}
\label{figpearls}
\end{figure}

This makes precise the picture of knots as pearls on a string (Figure \ref{figpearls}): a fixed prime factor occupies a region whose size stays bounded in probability as $n\to\infty$. In the terminology of \cite{Letter}, knots in these tubes are strongly localized with respect to the connected-sum measure of knot size.

\begin{example}[Example \ref{worked}, continued]\label{exloc}
The only knotted block has size $17$, so $M(P)=17$ for all trefoils built from the blocks of Example \ref{worked}, and replacing $x$ by $tx$ in $Q$ multiplies $G_K$ by $t^{17}$. With a second trefoil block of another size $m'$ between the same states, $Q_{ad}=x^{17}+x^{m'}$, and $Y$ takes the values $17$ and $m'$ with probabilities proportional to $x_0^{17}$ and $x_0^{m'}$: larger blocks are exponentially less likely. For $m'=27$ the two probabilities are $1/(1+x_0^{10})=0.8375\ldots$ and $0.1624\ldots$. Since $\nu=1$, the position $T_1$ is asymptotically uniform on $[0,1]$. This corresponds to the double pole in Step 3: the number of edges in the unknotted parts is divided between the two factors $N$ in about $n/2$ equally weighted ways.
\end{example}

\section{Certificates}\label{cert}
For subsets $S,S'$ of the cross-section and $z>0$ let
\[M(z)_{S,S'}=\sum_Gz^{|E(G)|+|S|},\]
where $G$ runs over the subgraphs of a layer such that $\deg_G(p)+[p\in S]+[p\in S']\in\{0,2\}$ for every position $p$. Let $M_{\ge4}(z)$ be the restriction of $M(z)$ to sets of even cardinality at least four. For $|S|=|S'|=2$ let
\[D(z)_{S,S'}=\sum_Gz^{|E(G)|+2},\]
where $G$ runs over the pairs of vertex-disjoint paths in a layer that join $S$ to $S'$, with either pairing.

\begin{proposition}\label{certificate}
Suppose that for some $0<z<1$ there are entrywise positive vectors $v,w$ and numbers $\theta_+<1<\theta_-$ with
\[M_{\ge4}(z)\,v\le\theta_+v,\qquad D(z)\,w\ge\theta_-w .\]
Then $b_{\T}\le\log(1/z)<h_U$.
\end{proposition}
\begin{proof}
A block with $g\ge2$ layers is determined by the subgraphs $G_1,\dots,G_g$ in its layers, the sets $S_1,\dots,S_{g-1}$ of positions at its interior sections, its end states, and its orientation. The sets $S_i$ have even cardinality, because they come from sections of the closed polygon $P$ that contains the block. They are nonempty, because $P$ is connected, and they do not have two elements, because the block has no interior $2$-section. So they have at least four elements. Note that a middle block itself is not connected. There are finitely many blocks with one layer. Forgetting the condition that the $G_i$ fit together to a part of a single polygon, we get
\[\sum_m|\B_m|z^m\le C+\sum_{k\ge0}y^TM_{\ge4}(z)^ky'\]
with nonnegative vectors $y,y'$ and a constant $C$ depending on $z$. The sum is finite because $M_{\ge4}(z)^kv\le\theta_+^kv$. Hence $b_{\T}\le\log(1/z)$.

Consider the polygons with at least one section all of whose sections are $2$-sections. Their first and last layers contain single paths joining the two positions, and their other layers are counted by $D$. By the argument in Lemma \ref{conn} they are unknotted. Every pair of positions occurs at the end of a first and of a last layer. By continuity $D(z')w\ge w$ for some $z'<z$, so $\sum_kc^TD(z')^kc'=\infty$ for all positive vectors $c,c'$. Thus $\sum_np_n(U)z'^n=\infty$, and $h_U\ge\log(1/z')>\log(1/z)$.
\end{proof}

\begin{theorem}\label{certified}
Every tube whose rectangular cross-section has at most $21$ vertices satisfies $b_{\T}<h_U$.
\end{theorem}
\begin{proof}[Computer-assisted proof]
For each tube we use the value $z=\mathbf k/2048$ in Table \ref{certtable}. The ancillary files \cite{Anc} contain, for each tube, positive integer vectors $v$ and $w$, and a program that verifies the two inequalities of Proposition \ref{certificate} for them. The verification uses integer arithmetic only.

\emph{Upper certificate.} The vector $M_{\ge4}(z)v$ is evaluated row by row. For each row of the cross-section the program runs through the sets of edges in the row and to the two neighbouring rows, which determine the degrees and hence the relation between $S$ and $S'$ in this row. Each product $x\,\mathbf k/2048$ is rounded up to an integer. All quantities are nonnegative, so the result is an upper bound.

\emph{Lower certificate.} All pairs of disjoint paths in a layer with at most $\lambda$ edges each are enumerated. They define a matrix $D_\lambda(z)\le D(z)$, and $D_\lambda(z)w$ is evaluated with every product rounded down.

Table \ref{certtable} shows the resulting values
\[\theta_+=\max_S\frac{(M_{\ge4}(z)v)_S}{v_S},\qquad\theta_-=\min_S\frac{(D_\lambda(z)w)_S}{w_S}.\]
In all cases $\theta_+<1<\theta_-$.
\end{proof}

\begin{table}[ht]\centering\small
\begin{tabular}{lrrrrr@{\qquad}lrrrrr}\toprule
tube&$A$&$\mathbf k$&$\theta_+\le$&$\theta_-\ge$&$\lambda$&tube&$A$&$\mathbf k$&$\theta_+\le$&$\theta_-\ge$&$\lambda$\\\midrule
$1\times1$&4&1228&0.130&1.295&3&$4\times2$&15&690&0.733&1.150&8\\
$2\times1$&6&1040&0.299&1.612&8&$3\times3$&16&670&0.746&1.114&8\\
$3\times1$&8&880&0.384&1.349&8&$7\times1$&16&708&0.816&1.083&9\\
$2\times2$&9&840&0.488&1.429&8&$5\times2$&18&650&0.767&1.024&8\\
$4\times1$&10&810&0.514&1.278&9&$8\times1$&18&690&0.899&1.036&10\\
$3\times2$&12&740&0.598&1.234&10&$4\times3$&20&630&0.876&1.033&8\\
$5\times1$&12&768&0.652&1.233&10&$9\times1$&20&677&0.992&1.003&19\\
$6\times1$&14&732&0.729&1.141&10&$6\times2$&21&632&0.918&1.005&8\\
\bottomrule
\end{tabular}
\caption{Certificates for Theorem \ref{certified}. The bounds for $\theta_+$ are rounded up and those for $\theta_-$ are rounded down.}\label{certtable}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[width=15.2cm,height=6.4cm,xmin=.3,xmax=17.7,ymin=-.06,ymax=.66,axis x line=none,axis y line=left,axis line style={gray},tick style={gray},
 y tick label style={font=\small,/pgf/number format/fixed},ytick={0,.1,.2,.3,.4,.5,.6},ymajorgrids,grid style={gray!22},ylabel={gap},label style={font=\small},clip=false]
\draw[gray] (axis cs:.3,0)--(axis cs:17.7,0);
\draw[gray,densely dotted] (axis cs:16.5,0)--(axis cs:16.5,.3);
\node[left,font=\small] at (axis cs:16.45,.27) {certified};
\node[right,font=\small,align=left] at (axis cs:16.55,.27) {not};
\fill[figblue] (axis cs:0.7,0) rectangle (axis cs:1.3,0.59922);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:1,0.59922) {$0.599$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:1.15,-.055) {$1\times1$};
\fill[figblue] (axis cs:1.7,0) rectangle (axis cs:2.3,0.36512);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:2,0.36512) {$0.365$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:2.15,-.055) {$2\times1$};
\fill[figblue] (axis cs:2.7,0) rectangle (axis cs:3.3,0.23148);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:3,0.23148) {$0.231$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:3.15,-.055) {$3\times1$};
\fill[figblue] (axis cs:3.7,0) rectangle (axis cs:4.3,0.19517);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:4,0.19517) {$0.195$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:4.15,-.055) {$2\times2$};
\fill[figblue] (axis cs:4.7,0) rectangle (axis cs:5.3,0.15484);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:5,0.15484) {$0.155$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:5.15,-.055) {$4\times1$};
\fill[figblue] (axis cs:5.7,0) rectangle (axis cs:6.3,0.11497);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:6,0.11497) {$0.115$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:6.15,-.055) {$3\times2$};
\fill[figblue] (axis cs:6.7,0) rectangle (axis cs:7.3,0.10474);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:7,0.10474) {$0.105$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:7.15,-.055) {$5\times1$};
\fill[figblue] (axis cs:7.7,0) rectangle (axis cs:8.3,0.06883);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:8,0.06883) {$0.069$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:8.15,-.055) {$6\times1$};
\fill[figblue] (axis cs:8.7,0) rectangle (axis cs:9.3,0.06738);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:9,0.06738) {$0.067$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:9.15,-.055) {$4\times2$};
\fill[figblue] (axis cs:9.7,0) rectangle (axis cs:10.3,0.05719);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:10,0.05719) {$0.057$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:10.15,-.055) {$3\times3$};
\fill[figblue] (axis cs:10.7,0) rectangle (axis cs:11.3,0.04135);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:11,0.04135) {$0.041$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:11.15,-.055) {$7\times1$};
\fill[figblue] (axis cs:11.7,0) rectangle (axis cs:12.3,0.03491);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:12,0.03491) {$0.035$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:12.15,-.055) {$5\times2$};
\fill[figblue] (axis cs:12.7,0) rectangle (axis cs:13.3,0.01961);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:13,0.01961) {$0.020$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:13.15,-.055) {$8\times1$};
\fill[figblue] (axis cs:13.7,0) rectangle (axis cs:14.3,0.02122);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:14,0.02122) {$0.021$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:14.15,-.055) {$4\times3$};
\fill[figblue] (axis cs:14.7,0) rectangle (axis cs:15.3,0.00170);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:15,0.00170) {$0.002$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:15.15,-.055) {$9\times1$};
\fill[figblue] (axis cs:15.7,0) rectangle (axis cs:16.3,0.01070);
\node[above,font=\scriptsize,inner sep=2pt] at (axis cs:16,0.01070) {$0.011$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:16.15,-.055) {$6\times2$};
\fill[figorange] (axis cs:16.7,0) rectangle (axis cs:17.3,-0.01339);
\node[below,font=\scriptsize,inner sep=2pt] at (axis cs:17,-0.01339) {$-0.013$};
\node[anchor=east,rotate=60,font=\small] at (axis cs:17.15,-.055) {$10\times1$};
\end{axis}
\end{tikzpicture}
\caption{The difference between the lower bound for $h_U$ obtained from $D$ and the upper bound for $b_{\T}$ obtained from $M_{\ge4}$, for the tubes of Table \ref{certtable} and the $10\times1$ tube, ordered by the number of vertices of the cross-section. A positive value means that a certificate exists. The values are floating-point estimates and serve only as an illustration; the proof uses the certificates in Table \ref{certtable}.}
\label{figgap}
\end{figure}

\begin{example}\label{excert}
(a) We continue Example \ref{worked}. In this family, sections with four points occur only in the interiors of the three wide blocks, and at most two of them follow each other. We describe the interiors of these blocks by a transfer matrix whose states also record the block and the position in it. This matrix plays the role of $M_{\ge4}$, but it differs from the matrix defined above, which uses only the degree conditions in an actual tube. It is nilpotent and has spectral radius $0$ for every $z$. The matrix corresponding to $D$ is given by the one-layer blocks. On the states $a,f$, where it has its nonzero eigenvalues, it is
\[\begin{pmatrix}0&z^4\\z^4&z^2\end{pmatrix},\qquad\text{with spectral radius}\quad\frac{z^2+\sqrt{z^4+4z^8}}2 .\]
For $z=0.86$ this is $1.0300\ldots>1$. Hence $h_U\ge\log(1/0.86)=0.1508\ldots$, in accordance with the exact value $0.1640\ldots$. Only the two additional blocks and $f\to f$ were used.

(b) For the $1\times1$ tube both matrices can be found by hand. The cross-section is a square with four positions. If $|S|=|S'|=4$, no edge can be used in the layer, so $M_{\ge4}(z)=(z^4)$. For $D(z)$ there are four sets $S$ of two adjacent positions and two sets of two opposite positions. From an adjacent pair there is one way to each adjacent pair, without edges to itself and with two edges to each of the other three, and one way with one edge to each opposite pair. From an opposite pair there is one way with one edge to each adjacent pair, one way without edges to itself, and two ways with two edges to the other opposite pair. So on vectors that take one value $p$ on the adjacent pairs and one value $q$ on the opposite pairs, $D(z)$ acts as
\[\begin{pmatrix}p\\q\end{pmatrix}\longmapsto z^2\begin{pmatrix}1+3z^2&2z\\4z&1+2z^2\end{pmatrix}\begin{pmatrix}p\\q\end{pmatrix}.\]
For $z=11/20$ and $(p,q)=(7,9)$ the two ratios $(D(z)w)_S/w_S$ are $1125421/1120000$ and $722249/720000$. Therefore
\[\theta_+=\Bigl(\frac{11}{20}\Bigr)^4=0.0915\ldots<1<\theta_-=\frac{722249}{720000},\]
and Proposition \ref{certificate} gives $b_{\T}\le\log(20/11)<h_U$. This is a proof by hand of Theorem \ref{certified} for the $1\times1$ tube. For larger tubes the computer does the same with larger matrices and vectors.
\end{example}

\begin{proof}[Proof of Theorem \ref{main}]
Combine Theorem \ref{certified} with Theorems \ref{sharp} and \ref{local}; for the size of the knotted part see also Theorem \ref{pearls}. We have $\mu=e^{h_U}>1$ by Proposition \ref{certificate}.
\end{proof}

\subsection*{Independent checks}
\begin{enumerate}
\item The vectors $v$ and $w$ were found by floating-point power iteration, which plays no role in the verification. Both inequalities were checked a second time for the same vectors with different algorithms. For the upper inequality the positions of a layer are processed one at a time, again in integer arithmetic with products rounded up. For the lower inequality the paths are listed separately and combined through their vertex sets, in exact rational arithmetic.
\item A further program lists all layer subgraphs explicitly. For the $1\times1$, $2\times1$, $3\times1$ and $2\times2$ tubes it confirms in exact arithmetic that the matrix with weights $z^{|E(G)|+|S'|}$ in place of $z^{|E(G)|+|S|}$ has an upper certificate, for $z=600/1024$, $520/1024$, $440/1024$ and $420/1024$, respectively. This matrix is the transpose of $M_{\ge4}(z)$.
\item All polygons with at most $16$ edges in the $1\times1$ and $2\times1$ tubes were enumerated. The number of those with at least one section and only $2$-sections agrees with the count from $D$, and the number of those with at least one section and no $2$-section is bounded by the count from $M_{\ge4}$.
\item The renewal equation \eqref{GU} was tested. Polygons of length less than $24$ are unknotted \cite{Diao}. All polygons of length at most $16$ in the $1\times1$ tube, $14$ in the $2\times1$ tube, $12$ in the $3\times1$ tube and $10$ in the $2\times2$ tube were cut into blocks, and the numbers of polygons were recomputed from the sets of blocks by \eqref{GU}. They agree with the direct counts.
\item For the $2\times1$ tube, $M_{\ge4}(z)$ has spectral radius one at $\log(1/z)\approx0.4464$ in floating-point arithmetic. This is close to the upper bound $0.446287$ in \cite{Beaton} for polygons without $2$-sections, which comes from a transfer matrix that records connectivity.
\end{enumerate}

\section{Wider tubes}\label{wide}
\subsection*{Limits of the certificates}
The number $21$ has no intrinsic meaning. It is the range in which the simple matrices of Section \ref{cert} suffice and were evaluated. Floating-point estimates indicate that they fail for the $10\times1$ tube, where they give the bounds $1.131$ for $b_{\T}$ from above and $1.117$ for $h_U$ from below (Figure \ref{figgap}). This says nothing about the inequality $b_{\T}<h_U$ itself. The lower bound can be improved by including unknotted blocks with sections of four or more edges, and the upper bound by recording connectivity. Some improvement of the upper bound is unavoidable for large cross-sections.
\begin{proposition}
If the cross-section contains $q$ disjoint unit squares that avoid some four positions, and $z^4(1+z^4)^q\ge1$ for $z=1/5$, then there is no $z$ that satisfies the hypotheses of Proposition \ref{certificate}.
\end{proposition}
\begin{proof}
Suppose that $z$ satisfies them. Then $z>e^{-h_U}\ge1/5$, because there are at most $6\cdot5^{n-1}$ self-avoiding walks of length $n$ from a given vertex. Let $S$ be the set of the four positions. The diagonal entry $M_{\ge4}(z)_{S,S}$ counts all subgraphs that consist of some of the $q$ squares, so it is at least $z^4(1+z^4)^q\ge1$. But $M_{\ge4}(z)v\le\theta_+v$ with $v>0$ and $\theta_+<1$ implies that all diagonal entries are less than $1$.
\end{proof}

\subsection*{Arbitrary cross-sections}
By Theorem \ref{blockentropy}, $h_K=h_U$ holds in a given tube if and only if $b(K)\le h_U$. The stronger condition $b_{\T}<h_U$ does not involve $K$. The following proposition shows that it fails in all sufficiently wide tubes. In this subsection we write $h_U^{\T}$ for the growth rate $h_U$ of the unknots in $\T$, and $b_U^{\T}\le b_{\T}$ for the growth rate of the unknotted blocks of $\T$, including first and last blocks and whole polygons. Let $\kappa$ and $\kappa_U$ be the growth rates of all polygons and of the unknots in $\Z^3$. It is known that $\kappa_U<\kappa$ \cite{SW,Pippenger}.
\begin{proposition}\label{widelimit}
As $\min(a,b)\to\infty$,
\[b_{\T_{a,b}}\to\kappa,\qquad b_U^{\T_{a,b}}\to\kappa_U,\qquad h_U^{\T_{a,b}}\to\kappa_U .\]
Consequently $b_{\T_{a,b}}>h_U^{\T_{a,b}}$ if $\min(a,b)$ is sufficiently large.
\end{proposition}
\begin{proof}
All these growth rates are monotone under inclusion of tubes. A block can be closed by paths in the layers next to its ends, which adds a number of edges bounded in terms of $\T$, and it is recovered from the resulting polygon by giving its position. The closure of an unknotted block is an unknot. Hence $b_{\T}\le\kappa$ and $b_U^{\T}\le h_U^{\T}\le\kappa_U$. It remains to show $\sup_{\T}b_{\T}\ge\kappa$ and $\sup_{\T}b_U^{\T}\ge\kappa_U$. We treat both cases together. Let $X_N$ be the number of $N$-edge polygons, respectively unknots, in $\Z^3$, let $\chi$ be $\kappa$ or $\kappa_U$ accordingly, and use coordinates $(x,y,z)$ with $x$ along the tube.

\emph{Stacking in the $y$-direction.} Let $N\ge6$ be even. After a permutation of the coordinates we may consider polygons with positive extent in the $x$- and $y$-directions. Each has an edge in the plane where $y$ is maximal and one in the plane where $y$ is minimal, and these are chosen by a fixed rule so that they are different. There are polynomially many possibilities for the positions and directions of these two edges relative to the point of minimal coordinates, and for the $y$-extent. So there is a family $\mathcal F_N$ with $|\mathcal F_N|\ge X_N/\mathrm{poly}(N)$ on which they are constant. Take $P_1,\dots,P_q\in\mathcal F_N$ and reflect every second one in the $y$-direction. Then consecutive polygons can be placed at distance one so that the chosen edges face each other, with no displacement in the $x$- and $z$-directions. Replace each facing pair by the two edges joining their endpoints. The result is a polygon of length $qN$ and $x$-extent at most $N/2$, it determines $P_1,\dots,P_q$, and it is an unknot if all $P_i$ are.

\emph{Stacking in the $x$-direction.} In the same way choose edges in the planes where $x$ is minimal and maximal. There is a family $\mathcal G$ of these polygons on which the positions and directions of the two edges and the $x$-extent are constant, with $|\mathcal G|\ge|\mathcal F_N|^q/\mathrm{poly}(qN)$. Stacking $k$ members of $\mathcal G$ along the tube, with every second one reflected, gives polygons $P$ of length $kqN$ and $x$-extent $\ell\le k(N/2+1)$. They lie in a tube whose cross-section depends only on $N$ and $q$.

\emph{Removing the $2$-sections.} Choose an edge $e$ of $P$ in its last layer. We may assume that $e$ is parallel to the $y$-axis. Enlarge the cross-section in the $z$-direction by an amount that depends only on $N$ and $q$, so that for some $d$ the translate $e'=e+(0,0,d)$ lies outside the range of $z$ occupied by $P$. Take the rectangle of width one that is spanned by $e'$ and the $x$-direction and has the same first and last layers as $P$. Add a new layer after the last one. The copies of $e$ and $e'$ in it are opposite sides of a flat rectangular band of length $d$. Remove $e$ and $e'$, continue their four endpoints to the new layer, and join them there by the two long sides of this band. The result is a single polygon. It is the connected sum of $P$ with the unknot along the band, so it has the type of $P$. It meets every section in at least four points, two of them on the rectangle or on the continuation of its sides, and the section before the new layer in exactly four. So it has no $2$-sections and is a single block. Its size is $kqN+2\ell+O_{N,q}(1)\le k(qN+N+2)+O_{N,q}(1)$, and it determines the $k$ members of $\mathcal G$. Letting $k\to\infty$ we obtain a tube $\T$ with
\[b\ \ge\ \frac{q\log|\mathcal F_N|-\log\mathrm{poly}(qN)}{qN+N+2},\]
where $b$ is $b_{\T}$, respectively $b_U^{\T}$. Now let $q\to\infty$ and then $N\to\infty$. The right side tends to $N^{-1}\log|\mathcal F_N|$ and then to $\chi$.

The last statement follows from $h_U^{\T}\le\kappa_U<\kappa$.
\end{proof}
Thus no refinement of the transfer matrices alone can establish the condition $b_{\T}<h_U^{\T}$ for every rectangular tube. For sufficiently wide tubes a different criterion is necessary, for example one that takes the knot types of the blocks into account. The proposition does not exclude that $b_U^{\T}<h_U^{\T}$ in every tube, but this difference tends to $0$ as the tube becomes wide.

In the other direction, in a fixed tube the inequality $b_{\T}<h_U$ always has a finite proof if it is true. Replace $M_{\ge4}$ by the transfer matrix that also records how the points of a section are connected on its left, restricted to the states that can be reached from an initial state of a block and from which a terminal state can be reached. Its spectral radius at $z$ is less than one if and only if $z<e^{-b_{\T}}$. Replace $D$ by the matrix $R_{\le L}$ of the unknotted middle blocks of size at most $L$. If $e^{-h_U}<z<e^{-b_{\T}}$, then $R(z)$ has finite entries and spectral radius greater than one, and so has $R_{\le L}(z)$ for large $L$. Conversely, if the spectral radii at some $z$ are smaller, respectively greater, than one, then $b_{\T}<\log(1/z)<h_U$.

\begin{problem}
Is $b(K)<h_U$ for every rectangular tube and every nontrivial $K$ realizable in it?
\end{problem}
If also the unknotted blocks had a growth rate smaller than $h_U$, then the proofs of Theorems \ref{sharp}, \ref{local} and \ref{pearls} would apply, since they use $b_{\T}$ only as a bound for the blocks that occur in polygons of type $U$ and $K$.

\begin{remark}[Fixed knot types]
Let $b^{\T}(K)$ be the growth rate $b(K)$ in $\T$, and $h_K^{\Z^3}$ the growth rate of the polygons of type $K$ in $\Z^3$. For every nontrivial $K$,
\[\kappa_U\ \le\ \lim_{\min(a,b)\to\infty} b^{\T_{a,b}}(K)\ \le\  h_K^{\Z^3}.\]
For the lower bound, form the connected sum of the unknots $P$ in the proof of Proposition \ref{widelimit} with one fixed polygon of type $K$ before the rectangle is added. This changes the size only by $O_{K,N,q}(1)$, and the result is a single block of type $K$. The upper bound follows from $b^{\T}(K)\le h_K^{\T}\le h_K^{\Z^3}$. So if the exponential part of the conjecture holds in $\Z^3$, then $h_U^{\T}-b^{\T}(K)$ tends to $0$ as well, and a gap for fixed $K$ cannot be uniform in the cross-section.
\end{remark}

\begin{problem}
Determine the amplitudes $\rho_{\J}$, or rigorous bounds for them, for the trefoil in the $2\times1$ and $3\times1$ tubes.
\end{problem}

\begin{remark}[Links]
The matrix $M_{\ge4}$ ignores connectivity, so it also bounds the number of blocks of non-split links that contain additional closed components. An extension of Theorem \ref{sharp} to non-split links would require keeping track of the components at which the connected sums are formed. We have not carried this out.
\end{remark}

\section*{Acknowledgements}
The author used ChatGPT (OpenAI) and Claude (Anthropic) as research assistants in developing the mathematical arguments, exploring and checking proofs, implementing and verifying the computational certificates, and preparing the manuscript. The author takes full responsibility for the mathematical statements, proofs, computational results, and final presentation of this work.

\end{document}